\documentclass[10pt,letterpaper,reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{BronteRed}{HTML}{A43C3C}
\definecolor{KleinBlue}{HTML}{002FA7}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=BronteRed,
  citecolor=KleinBlue,
  urlcolor=black,
  pdftitle={Fibrewise isomorphisms of complete intersections},
  pdfauthor={Yunkai Ji},
  pdfkeywords={Complete intersections, fibrewise isomorphisms, Pukhlikov's conjecture}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\OO}{\mathcal{O}}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\GL}{GL}

\title[Fibrewise isomorphisms of complete intersections]
  {Fibrewise isomorphisms of complete intersections}
\author{Yunkai Ji}
\address{Mathematical Sciences Research Center, Chongqing University of Technology,
Chongqing 400054, China}
\email{\textrm{\href{mailto:blsm96197@gmail.com}{blsm96197@gmail.com}}}
\urladdr{\textrm{\href{https://friedrichsan.github.io/}{https://friedrichsan.github.io/}}}

\begin{document}

\begin{abstract}
We prove a conjecture of Pukhlikov on fibrewise isomorphisms of
complete intersections over an algebraically closed field of arbitrary
characteristic. Let $C$ be a smooth curve and $p\in C$ a closed point.
Let $X,X'\subseteq C\times\PP^N$ be smooth varieties
flat over $C$ with fibres complete intersections of multidegree
$(d_1,\ldots,d_k)$. Suppose that $d_i\ge2$ for every $i$, $k\ge2$
and $N-k\ge3$. Then any isomorphism between $X$ and $X'$ over
$C\setminus\{p\}$ extends uniquely over $C$ unless $k=2$, $d_1=d_2=2$
and $N$ is odd. We give a counterexample for every odd $N\ge5$.
We do not assume that the fibres are smooth.
\end{abstract}

\maketitle

\section{Introduction}

We work over an algebraically closed field $\Bbbk$ of arbitrary
characteristic.
Let $C$ be a smooth integral curve, $p\in C$ a closed point and
$C^*=C\setminus\{p\}$. Let $X,X'\subseteq C\times\PP^N$ be smooth
closed subvarieties flat over $C$. For $q\in C$ suppose that the fibres
$X_q$ and $X'_q$ over $q$ are scheme-theoretic complete intersections
in $\PP^N_{\kappa(q)}$ of multidegree $(d_1,\ldots,d_k)$, where
\[
  2\le d_1\le\cdots\le d_k,\qquad n=\dim X_q=N-k.
\]
We do not assume that the special fibres or the generic fibres are smooth.

Let $\chi^*\colon X|_{C^*}\to X'|_{C^*}$ be an isomorphism over $C^*$.
Is the induced birational map $\chi\colon X\dashrightarrow X'$
an isomorphism?

In 2000, Pukhlikov \cite[Theorem~1]{Puk00} proved over $\mathbb C$
that $\chi$ is an isomorphism if $k=1$, $n\ge2$ and $d_1\ge3$.
In \cite[\S2]{Puk00} he also conjectured that for each $k\ge2$ there
exist an integer $M_*\ge k+2$ and a finite set
$S\subseteq\mathbb Z_{\ge2}^k$ such that $\chi$ is an isomorphism
if $N\ge M_*$ and $(d_1,\ldots,d_k)\notin S$.
See also \cite[Conjecture~3.1]{Puk10}.

\begin{theorem}\label{thm:main}
Suppose that $k\ge2$ and $n\ge3$. Then $\chi^*$ extends uniquely to
an isomorphism $\chi\colon X\to X'$ over $C$ unless $k=2$, $d_1=d_2=2$
and $N$ is odd.

For every odd $N\ge5$ there exist $C$, $p$ and $X$ as above with
$k=2$ and $d_1=d_2=2$ and an involution of $X|_{C^*}$ over $C^*$
which does not extend to an automorphism of $X$ over $C$.
\end{theorem}

Thus in \cite[Conjecture~3.1]{Puk10} we may take $M_*=k+3$ and
$S=\varnothing$ for $k\ge3$. For $k=2$ we may take $M_*=5$ and
$S=\{(2,2)\}$. By Example~\ref{ex:two}, $(2,2)\in S$ for any
choice of $M_*$ when $k=2$. For $M_*=k+2$ see Corollary~\ref{cor:surface}.

Let $R$ be a discrete valuation ring containing $\Bbbk$ with uniformiser
$t$ such that $\Bbbk\to R/(t)$ is an isomorphism. Denote by $K$ the
fraction field of $R$ and by $p$ the closed point of $\Spec R$.

\begin{theorem}\label{thm:local}
Let $X,X'\subseteq\PP^N_R$ be regular closed subschemes flat over $R$.
Suppose that the fibres of $X\to\Spec R$ and $X'\to\Spec R$ are
complete intersections of multidegree $(d_1,\ldots,d_k)$, where
$2\le d_1\le\cdots\le d_k$, $k\ge2$ and $n=N-k\ge2$.
Let $g\in\PGL_{N+1}(K)$ with $g(X_K)=X'_K$. If
$g\notin\PGL_{N+1}(R)$, then $X_p$ and $X'_p$ are singular,
$k=2$, $d_1=d_2=2$ and $N=2s-1$ for some integer $s$. Moreover,
after changing the homogeneous coordinates of $\PP^N_R$ for $X$
and $X'$ separately, we have
\[
  g([u_1:\cdots:u_s:v_1:\cdots:v_s])
   =[u_1:\cdots:u_s:tv_1:\cdots:tv_s].
\]
\end{theorem}

In 2013, Benoist \cite[Theorem~2.1]{Ben13} proved the separatedness of
the moduli stack of smooth complete intersections polarised by
$\OO(1)$ other than quadric hypersurfaces. In the notation of Theorem~\ref{thm:local}, by
\cite[Lemma~2.2(iii)]{Ben13} we have $g\in\PGL_{N+1}(R)$ if $X$ and
$X'$ are smooth over $R$. In \cite[\S2.1.2(iv)]{Ben13} Benoist formulated
Pukhlikov's question for regular $X$ and $X'$.
See also \cite[Proposition~3.2]{CPZ17} for a criterion in terms of
linear sections and projections of $X_p$ and $X'_p$.

By Theorem~\ref{thm:local}, for $k\ge2$ and $n\ge2$ regularity of $X$
and $X'$ suffices except for intersections of two quadrics in $\PP^{2s-1}$.
Even in this case, $g\in\PGL_{N+1}(R)$ if $X_p$ or $X'_p$ is smooth.

Suppose that $g\notin\PGL_{N+1}(R)$. As in
\cite[\S\S2.3--2.4]{Ben13}, after changing coordinates we may take
$M=\operatorname{diag}(t^{a_0},\ldots,t^{a_N})$ representing $g$, where
$0=a_0\le\cdots\le a_N=b$ and $b>0$. For a homogeneous equation $G$
of $X'$ with $\bar G\ne0$ write
\[
  G(Mx)=t^mF(x),\qquad F\in R[x_0,\ldots,x_N],\qquad \bar F\ne0,
\]
where a bar denotes reduction modulo $t$. By flatness $F$ vanishes
on $X$. As pointed out in \cite[\S2.1.2]{Ben13}, even if $\bar G$ is
a minimal generator of the homogeneous ideal of $X'_p$, we cannot
assume that $\bar F$ is a minimal generator of the homogeneous ideal
of $X_p$. For $d_1=2<d_2$, Benoist subtracts a multiple of the quadric
from an equation of degree $d_2$ \cite[\S2.4.4]{Ben13}.

Take $P\in\Bbbk^{N+1}$ with $[P]\in X_p$ and $P'=\overline{MP}\ne0$.
If $m=b$, then
\[
  G(MP)=t^bF(P)\in t^{b+1}R\subseteq t^2R.
\]
In Lemma~\ref{lem:diff} we compute $G(MP)$ modulo $t^2$ and express
$dG_{P'}$ in terms of the partial derivatives of $\bar F$ at $P$
with respect to the variables $v_j$ of weight $b$.

Suppose that $d_1=\cdots=d_r=2<d_{r+1}$. Take equations
$Q'_1,\ldots,Q'_r,G$ of $X'$ of degrees $2,\ldots,2,d_{r+1}$
whose reductions form part of a minimal system of generators of the
homogeneous ideal of $X'_p$. In Lemma~\ref{lem:quadrics} we show that
\[
 Q'_i(Mx)=t^bQ_i(x),\qquad m=b,\qquad
 \bar F=\sum_{i=1}^r A_i\bar Q_i.
\]
Since $\bar Q_i(P)=0$, we have
\[
 \frac{\partial\bar F}{\partial v_j}(P)
   =\sum_{i=1}^r A_i(P)\frac{\partial\bar Q_i}{\partial v_j}(P).
\]
Thus the matrix of partial derivatives of $\bar Q_1,\ldots,\bar Q_r,\bar F$
with respect to the $v_j$ at $P$ has rank at most $r$. By
Lemma~\ref{lem:diff} the rank is $r+1$.

\medskip
\noindent\textbf{Methodology.}
ChatGPT (OpenAI) assisted in developing the proof of
Theorem~\ref{thm:local} and in preparing the manuscript.

\section{Equations of the special fibre}

In Theorem~\ref{thm:local} put $Y=X_p$, $Y'=X'_p$ and write
$x=(x_0,\ldots,x_N)$. For a closed subscheme $Z\subseteq\PP^N_A$,
where $A=R$, $K$ or $\Bbbk$, denote by $I(Z)$ the homogeneous ideal
of $Z$. For $e\ge0$ we have
\[
 I(Z)_e=\ker\big(A[x]_e\longrightarrow H^0(Z,\OO_Z(e))\big).
\]
For $F\in R[x]$ denote by $\bar F$ its reduction modulo $t$.

By \cite[Proposition~2.3 and Lemma~2.4]{Ben13} every equation of $Y$
lifts to an equation of $X$. Indeed, since $X$ is
flat over $R$, we have $I(X)_e\cap tR[x]_e=tI(X)_e$. Thus reduction
modulo $t$ induces an injection
\[
 I(X)_e/tI(X)_e\longrightarrow I(Y)_e,\qquad
 F\bmod tI(X)_e\longmapsto\bar F.
\]
Since $X_K$ and $Y$ are complete intersections of the same multidegree,
by the Koszul resolution we have
\[
 \dim_\Bbbk\big(I(X)_e/tI(X)_e\big)
 =\rank_R I(X)_e=\dim_K I(X_K)_e=\dim_\Bbbk I(Y)_e.
\]
Hence the injection is an isomorphism.

Put $\mathfrak a=(x_0,\ldots,x_N)\subseteq\Bbbk[x]$. We call a homogeneous
polynomial $f\in I(Y)$ a \emph{minimal generator} if
$f\notin\mathfrak a I(Y)$. Let $F_1,\ldots,F_\ell\in I(X)$ be homogeneous
polynomials such that the classes of $\bar F_1,\ldots,\bar F_\ell$ in
$I(Y)/\mathfrak a I(Y)$ are linearly independent. Take homogeneous
$F_{\ell+1},\ldots,F_k\in I(X)$ such that the classes of
$\bar F_1,\ldots,\bar F_k$ form a basis of $I(Y)/\mathfrak a I(Y)$. Since the $\bar F_i$ generate $I(Y)$,
for every $e\ge0$ we have
\[
 I(X)_e=\sum_{i=1}^k R[x]_{e-\deg F_i}F_i+tI(X)_e.
\]
Here $R[x]_j=0$ if $j<0$. Thus $I(X)=(F_1,\ldots,F_k)$ by
Nakayama's lemma.

Since $R/(t^2)\cong\Bbbk[t]/(t^2)$, for $F\in R[x]$ write
\[
 F\equiv\bar F+tF^{(1)}\pmod{t^2},\qquad F^{(1)}\in\Bbbk[x].
\]
Let $P\in\Bbbk^{N+1}\setminus\{0\}$ with $[P]\in Y$. We regard $P$ as
a closed point of $\A_R^{N+1}$ over $p$. For $F\in I(X)$ the class of
$F$ in $\mathfrak m_P/\mathfrak m_P^2$, where $\mathfrak m_P$ is the
maximal ideal of $\OO_{\A_R^{N+1},P}$, is
\[
 dF_P=\sum_{j=0}^N\frac{\partial\bar F}{\partial x_j}(P)\,dx_j
             +F^{(1)}(P)\,dt.
\]
Let $\pi\colon\A_R^{N+1}\setminus V(x_0,\ldots,x_N)\to\PP^N_R$ be the
natural morphism. Since $\pi^{-1}(X)\to X$ is a $\mathbb G_m$-bundle
and $X$ is regular, $\pi^{-1}(X)$ is regular of codimension $k$. Thus
\begin{equation}\label{eq:jac}
 \rank\left(
 \left(\frac{\partial\bar F_i}{\partial x_j}(P)\right)_{i,j}
 \ \bigg|\ \left(F_i^{(1)}(P)\right)_i
 \right)=k.
\end{equation}
In particular, $d(F_1)_P,\ldots,d(F_\ell)_P$ are linearly independent.
We will also use \eqref{eq:jac} for the equations of $X'$.

\begin{lemma}[{cf.~\cite[Lemma~3.1]{Puk10}}]\label{lem:sing}
The singular loci of $Y$ and $Y'$ are finite. Moreover, $Y$ and $Y'$
are reduced and neither is contained in a hyperplane.
\end{lemma}

\begin{proof}
Suppose that there is an integral projective curve
$\Gamma\subseteq\Sing Y$. Reorder the $F_i$ so that $\deg F_i=d_i$.
Consider the homomorphisms
\[
 \begin{aligned}
 \alpha\colon\bigoplus_{i=1}^k\OO_\Gamma(-d_i)
 &\longrightarrow \OO_\Gamma(-1)^{\oplus(N+1)},&
 (h_i)&\longmapsto
 \left(\sum_{i=1}^k h_i\frac{\partial\bar F_i}{\partial x_j}\right)_{0\le j\le N},\\
 \beta\colon\bigoplus_{i=1}^k\OO_\Gamma(-d_i)
 &\longrightarrow\OO_\Gamma,&
 (h_i)&\longmapsto\sum_{i=1}^k h_iF_i^{(1)}.
 \end{aligned}
\]
For any closed point $q\in\Gamma$, by \eqref{eq:jac} and the
Jacobian criterion,
\[
 k=\rank(\alpha,\beta)(q)\le\rank\alpha(q)+1\le k.
\]
Thus $\ker\alpha$ is a line bundle and
$\beta|_{\ker\alpha}\colon\ker\alpha\to\OO_\Gamma$ is an isomorphism.
This gives
\[
 0\ne H^0(\Gamma,\ker\alpha)
 \subseteq\bigoplus_{i=1}^k H^0(\Gamma,\OO_\Gamma(-d_i))=0,
\]
a contradiction. Thus $\Sing Y$ is finite. Since $Y$ is a complete
intersection of pure dimension $n\ge2$, $Y$ is Cohen--Macaulay and
generically reduced. Hence $Y$ is reduced. Moreover, $I(Y)_1=0$ since
$d_1\ge2$. The same argument applies to $Y'$.
\end{proof}

Suppose that $g\notin\PGL_{N+1}(R)$. By the elementary divisor theorem,
after two changes of coordinates over $R$ we may write
\[
 g([x])=[Mx],\qquad M=\operatorname{diag}(t^{a_0},\ldots,t^{a_N}),
 \qquad 0=a_0\le\cdots\le a_N=b.
\]
Here $b>0$. Write $x=(u,z,v)$, where
\[
  u=(x_i)_{a_i=0},\qquad z=(x_i)_{0<a_i<b},\qquad v=(x_i)_{a_i=b}.
\]
Put $u=(u_1,\ldots,u_a)$ and $v=(v_1,\ldots,v_c)$.

Let $G=\sum_I G_I x^I\in I(X')_d$ with $\bar G\ne0$. Put
\[
 \wt(x^I)=\sum_{i=0}^N a_i I_i,\qquad
 m=\min_{G_I\ne0}\{\ord_t G_I+\wt(x^I)\}.
\]
Then
\begin{equation}\label{eq:transform}
 G(Mx)=t^mF(x),\qquad F\in R[x]_d,\qquad \bar F\ne0.
\end{equation}
Since $g(X_K)=X'_K$ and $X$ is flat over $R$,
$F\in I(X_K)_d\cap R[x]_d=I(X)_d$. For a monomial $x^I$ of $\bar G$
we have $\wt(x^I)\ge m$. For a monomial $x^I$ of $\bar F$ we have
$\wt(x^I)=m-\ord_t G_I\le m$.

By Lemma~\ref{lem:sing} take $P=(u_0,z_0,v_0)\in\Bbbk^{N+1}$ such that
$[P]\in Y$ and $u_0\ne0$. Put $P'=\overline{MP}=(u_0,0,0)$.
For $G$ as in \eqref{eq:transform}, since $\bar F(P)=0$, we have
\begin{equation}\label{eq:section}
 G(MP)=t^m F(P)\in t^{m+1}R.
\end{equation}
In particular, $\bar G(P')=0$. Since every equation of $Y'$ lifts to
an equation of $X'$, $[P']\in Y'$.

\begin{lemma}\label{lem:diff}
In \eqref{eq:transform} suppose that $\bar G$ is a minimal generator of
$I(Y')$. Then $m\le b$. If $\bar F$ is also a minimal generator of
$I(Y)$, then $(d-1)b\le m$.

Let $G_1,\ldots,G_\ell\in I(X')$ be homogeneous polynomials such that
the classes of $\bar G_1,\ldots,\bar G_\ell$ in $I(Y')/\mathfrak a I(Y')$
are linearly independent. Suppose that
$G_i(Mx)=t^bF_i(x)$ with $F_i\in I(X)$ for every $i$. Then
\[
  \rank\left(\frac{\partial\bar F_i}{\partial v_j}(P)
       \right)_{1\le i\le\ell,\,1\le j\le c}=\ell.
\]
\end{lemma}

\begin{proof}
Suppose that $m\ge b$. If $a_i<b$, then a monomial of $\bar G$ contributing
to $\partial\bar G/\partial x_i(P')$ must be $x_i$ times a monomial
in $u$. This would have weight $a_i<b\le m$. Thus
\[
 \frac{\partial\bar G}{\partial x_i}(P')=0\qquad(a_i<b).
\]
For $1\le j\le c$, differentiating \eqref{eq:transform} gives
\[
 t^b\frac{\partial G}{\partial v_j}(Mx)
     =t^m\frac{\partial F}{\partial v_j}(x),\qquad
 \frac{\partial\bar G}{\partial v_j}(P')
    =\begin{cases}
        0 &\text{if }m>b,\\
        \dfrac{\partial\bar F}{\partial v_j}(P)&\text{if }m=b.
      \end{cases}
\]

Write $MP\equiv P'+t\xi\pmod {t^2}$ with $\xi\in\Bbbk^{N+1}$.
Since $m\ge b\ge1$, by \eqref{eq:section} we have
\[
 0\equiv G(MP)\equiv
 \bar G(P')+t\left(G^{(1)}(P')+
    \sum_{i=0}^N\xi_i\frac{\partial\bar G}{\partial x_i}(P')\right)
 \pmod {t^2}.
\]
Hence, denoting by $\xi_{v_j}$ the entry of $\xi$ corresponding to $v_j$,
\begin{equation}\label{eq:differential}
 dG_{P'}=\sum_{j=1}^c\frac{\partial\bar G}{\partial v_j}(P')
                (dv_j-\xi_{v_j}\,dt).
\end{equation}
If $m>b$, then $dG_{P'}=0$, contradicting \eqref{eq:jac} for $X'$.

Suppose that $\bar F$ is a minimal generator of $I(Y)$. Since $F$ is
homogeneous of degree $d$, for $y=(y_0,\ldots,y_N)$ we have
\[
  F(t^bM^{-1}y)=t^{-m}G(t^by)=t^{db-m}G(y).
\]
The least and greatest exponents of $t^bM^{-1}$ are $0$ and $b$.
Since $\bar G\ne0$, applying the first assertion to $g^{-1}$ and $F$
gives $db-m\le b$. Thus $(d-1)b\le m$.

Finally, applying \eqref{eq:differential} to each $G_i$, we get
\[
 d(G_i)_{P'}=\sum_{j=1}^c\frac{\partial\bar F_i}{\partial v_j}(P)
                 (dv_j-\xi_{v_j}\,dt)
 \qquad(1\le i\le\ell).
\]
By \eqref{eq:jac} for $X'$, the $d(G_i)_{P'}$ are linearly independent.
Hence the matrix $\big(\frac{\partial\bar F_i}{\partial v_j}(P)\big)_{i,j}$
has rank $\ell$.
\end{proof}

\section{Quadratic equations}

\begin{lemma}\label{lem:quadrics}
In Theorem~\ref{thm:local}, if $g\notin\PGL_{N+1}(R)$, then
$d_1=\cdots=d_k=2$.
\end{lemma}

\begin{proof}
In \eqref{eq:transform} take $d=d_1$. Since
$I(Y)_e=I(Y')_e=0$ for $e<d_1$, $\bar F$ and $\bar G$ are minimal
generators of $I(Y)$ and $I(Y')$, respectively. By Lemma~\ref{lem:diff},
\[
 (d_1-1)b\le m\le b.
\]
As $d_1\ge2$ and $b>0$, we have $d_1=2$ and $m=b$.

Put $r=\#\{i\mid d_i=2\}$. Take $Q'_1,\ldots,Q'_r\in I(X')_2$ such
that $\bar Q'_1,\ldots,\bar Q'_r$ form a basis of $I(Y')_2$. Write
\[
 Q'_i(Mx)=t^bQ_i(x),\qquad Q_i\in I(X)_2,\quad 1\le i\le r.
\]
Since every monomial of $\bar Q_i$ has weight at most $b$, we have
\begin{equation}\label{eq:quadrics}
 \bar Q_i(u,z,v)=\sum_{j=1}^c L_{ij}(u)v_j+H_i(u,z)
 \qquad(1\le i\le r),
\end{equation}
where the $L_{ij}$ are linear forms and the $H_i$ are quadratic forms.
By Lemma~\ref{lem:diff},
\[
 \rank (L_{ij}(u_0))_{i,j}
   =\rank\left(\frac{\partial\bar Q_i}{\partial v_j}(P)\right)_{i,j}
   =r=\dim_\Bbbk I(Y)_2.
\]
Hence $\bar Q_1,\ldots,\bar Q_r$ form a basis of $I(Y)_2$.

Suppose that $r<k$. Take $d=d_{r+1}$ and $G\in I(X')_d$ such that
$\bar G$ is a minimal generator of $I(Y')$. Define $m$ and $F$ by
\eqref{eq:transform}. If $\bar F$ is a minimal generator of $I(Y)$,
then $2b\le(d-1)b\le m\le b$ by Lemma~\ref{lem:diff}, a contradiction.
Since $d$ is the least $d_i$ greater than $2$, we have
$\bar F\in(\mathfrak a I(Y))_d=\sum_{i=1}^r\Bbbk[x]_{d-2}\bar Q_i$.
Write
\begin{equation}\label{eq:relation}
 \bar F=\sum_{i=1}^r A_i\bar Q_i,\qquad A_i\in\Bbbk[x]_{d-2}.
\end{equation}

If $m<b$, then $\bar F\in\Bbbk[u,z]$. Put
$U=\{u\in\A^a\mid\rank(L_{ij}(u))_{i,j}=r\}$. Since $u_0\in U$,
$U$ is a nonempty open subset of $\A^a$. Fix closed points $u\in U$
and $z\in\A^{N+1-a-c}$. The linear map
\[
 \Bbbk^c\longrightarrow\Bbbk^r,\qquad
 v\longmapsto\left(\sum_{j=1}^cL_{ij}(u)v_j\right)_{1\le i\le r}
\]
is surjective. Take $v$ mapping to $(-H_i(u,z))_{1\le i\le r}$.
By \eqref{eq:quadrics} and \eqref{eq:relation},
\[
 \bar F(u,z)=\sum_{i=1}^r A_i(u,z,v)\bar Q_i(u,z,v)=0.
\]
As $U\times\A^{N+1-a-c}$ is dense in $\A^{N+1-c}$, we have
$\bar F=0$, a contradiction. Hence $m=b$ by Lemma~\ref{lem:diff}.

For $1\le j\le c$, since $[P]\in Y$, we have
\[
 \frac{\partial\bar F}{\partial v_j}(P)
 =\sum_{i=1}^r\left(
    \frac{\partial A_i}{\partial v_j}(P)\bar Q_i(P)
    +A_i(P)\frac{\partial\bar Q_i}{\partial v_j}(P)\right)
 =\sum_{i=1}^r A_i(P)L_{ij}(u_0).
\]
But $\bar Q'_1,\ldots,\bar Q'_r,\bar G$ are linearly independent
modulo $\mathfrak a I(Y')$. Applying Lemma~\ref{lem:diff} to
$Q'_1,\ldots,Q'_r,G$ gives
\[
 r+1=\rank
 \begin{pmatrix}
   (L_{ij}(u_0))_{i,j}\\[2pt]
   \left(\dfrac{\partial\bar F}{\partial v_j}(P)\right)_j
 \end{pmatrix}
 =r,
\]
a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Suppose that $g\notin\PGL_{N+1}(R)$. By Lemma~\ref{lem:quadrics},
$d_1=\cdots=d_k=2$. Replacing $(X,X',M)$ by $(X',X,t^bM^{-1})$
if necessary, we may assume that $a\ge c$. Take $Q'_1,\ldots,Q'_k$
as in the proof of Lemma~\ref{lem:quadrics}.

Every monomial of $\bar Q'_i$ has weight at least $b$. Thus
\[
 \PP^{a-1}\cong\Lambda=\{z=v=0\}\subseteq Y',\qquad
 \frac{\partial\bar Q'_i}{\partial x_j}\bigg|_\Lambda=0
 \quad\text{if }a_j<b.
\]
Since $Q'_i(u,0,0)=t^b Q_i(u,0,0)$, we also have
$(Q'_i)^{(1)}|_\Lambda=0$ if $b\ge2$.

Let $[\lambda_1:\cdots:\lambda_k]$ be the homogeneous coordinates of
$\PP^{k-1}$. On $\Lambda\times\PP^{k-1}$ put
\[
 \begin{aligned}
 B_j(u,\lambda)&=\sum_{i=1}^k\lambda_i
        \frac{\partial\bar Q'_i}{\partial v_j}(u,0,0)
       \in H^0(\Lambda\times\PP^{k-1},\OO(1,1))
           &&(1\le j\le c),\\
 B_0(u,\lambda)&=\sum_{i=1}^k\lambda_i(Q'_i)^{(1)}(u,0,0)
       \in H^0(\Lambda\times\PP^{k-1},\OO(2,1)).
 \end{aligned}
\]
By \eqref{eq:jac} for $X'$,
\[
 \bigcap_{j=0}^c V(B_j)=\varnothing,\qquad B_0=0\quad\text{if }b\ge2.
\]
Let $Z\subseteq\Lambda\times\PP^{k-1}$ be a positive dimensional
closed subvariety. Since $\OO(1,1)|_Z$ and $\OO(2,1)|_Z$ are ample,
$Z\cap V(B_j)\ne\varnothing$. Thus
$\dim(Z\cap V(B_j))\ge\dim Z-1$ for $0\le j\le c$. Applying this
successively to $B_1,\ldots,B_c$ and, if $b=1$, also to $B_0$, we get
\[
 c\le a\le a+k-2=\dim(\Lambda\times\PP^{k-1})
   <\begin{cases}c+1&\text{if }b=1,\\ c&\text{if }b\ge2.\end{cases}
\]
Hence $b=1$, $k=2$ and $a=c$. In particular, $N+1=a+c=2a$ and
$M=\operatorname{diag}(I_a,tI_a)$.

Since $\dim(\Lambda\times\PP^1)=a=c$, we can take
$([u],[\lambda])\in\bigcap_{j=1}^c V(B_j)$. Then
\[
  \lambda_1 d(\bar Q'_1)_{(u,0)}
 +\lambda_2 d(\bar Q'_2)_{(u,0)}=0.
\]
Thus $[u:0]\in\Sing Y'$. Applying the same argument to
$(X',X,tM^{-1})$ gives $\Sing Y\ne\varnothing$.
\end{proof}

\section{Fibrewise isomorphisms}

For the following lemma without the assumptions on regularity and
geometric normality, see \cite[Corollary~7.2.3]{CS24}. We give a
proof in the case we need.

\begin{lemma}[{cf.~\cite[Exercise~20.7, p.~138]{Har10}}]\label{lem:pic}
Let $K$ be a field and $Y\subseteq\PP^N_K$ a regular complete
intersection of dimension $n\ge2$. Put $H=\OO_Y(1)$. If $n\ge3$,
then $\Pic(Y)=\mathbb Z[H]$. If $n=2$ and $Y$ is geometrically
normal, then $\Pic(Y)/\mathbb Z[H]$ is torsion-free.
\end{lemma}

\begin{proof}
Let $E/K$ be a field extension. If $M\in\Pic(Y)$ and
$M_E\cong\OO_{Y_E}$, then by the Koszul resolution
$H^0(Y,M)\otimes_K E\cong H^0(Y_E,\OO_{Y_E})=E$. A nonzero section
of $M$ is nowhere vanishing after base change to $E$, hence trivialises
$M$. Applying this to $M(-a)$ we get an injection
\[
 \Pic(Y)/\mathbb Z[H]\hookrightarrow
 \Pic(Y_E)/\mathbb Z[H_E].
\]

We argue by induction on $k=\operatorname{codim}Y$. If $k=0$ there
is nothing to prove. Write $Y=V(F_1,\ldots,F_k)$ with $d_i=\deg F_i$
and $d_1\le\cdots\le d_k$. Take $L\in\Pic(Y)$. If $n=2$, suppose
that the class of $L$ modulo $\mathbb Z[H]$ has finite order $r$.
We show that $L\cong\OO_Y(c)$ for some $c\in\mathbb Z$.

Suppose first that $n=2$ and $\operatorname{char}K=p>0$. We claim
that $p\nmid r$. Let $F$ be an algebraic closure of $K$ and put
$T=Y_F$ and $P=\PP^N_F$. Then $T$ is normal and
$H^0(T,\OO_T)=F$, so $T$ is integral. Suppose that $p\mid r$. Then
$M=L_F^{\otimes(r/p)}$ has order $p$ modulo $\mathbb Z[H_F]$ by
the above injection. Write $M^{\otimes p}\cong\OO_T(a)$.

The conormal sequence
\[
 0\longrightarrow\bigoplus_{i=1}^k\OO_T(-d_i)
 \longrightarrow\Omega^1_{P/F}|_T\longrightarrow\Omega^1_{T/F}
 \longrightarrow0
\]
is exact on the left since $T$ is generically smooth over $F$ and
the conormal sheaf is locally free. Since $H^1(T,\OO_T(-d_i))=0$
by the Koszul resolution, the Euler sequence
\[
 0\longrightarrow\Omega^1_{P/F}|_T\longrightarrow
 \OO_T(-1)^{\oplus(N+1)}\xrightarrow{\ (x_0,\ldots,x_N)\ }\OO_T
 \longrightarrow0
\]
gives
\[
 H^0(T,\Omega^1_{T/F})=0,\qquad
 F\hookrightarrow H^1(T,\Omega^1_{P/F}|_T)
 \hookrightarrow H^1(T,\Omega^1_{T/F}).
\]
The image of $1$ under the composition is, up to sign,
$c_1(\OO_T(1))$, where $c_1$ is induced by $f\mapsto df/f$.
Indeed, lifting $1$ to $e_i/x_i$ on $\{x_i\ne0\}$ in the Euler
sequence gives the cocycle $d(x_j/x_i)/(x_j/x_i)$.
Thus $a c_1(\OO_T(1))=p c_1(M)=0$ and $p\mid a$. Replacing $M$
by $M(-a/p)$, we may assume that $M^{\otimes p}\cong\OO_T$.

Fix such an isomorphism. Take local generators $s_i$ of $M$ on
open sets $U_i$ covering $T$ and write $s_i=g_{ij}s_j$. Denote by
$f_i\in\OO_T^*(U_i)$ the image of $s_i^{\otimes p}$. Since
$f_i=g_{ij}^pf_j$, the $df_i/f_i$ glue to a section of
$\Omega^1_{T/F}$. Hence $df_i=0$.

Put $B=F(T)$. We have $\ker(d\colon B\to\Omega^1_{B/F})=B^p$.
Indeed, $B/B^p$ is finite since $F$ is perfect and $B$ is finitely
generated over $F$. If $z_1\notin B^p$, successively adjoin
$z_i\notin B^p(z_1,\ldots,z_{i-1})$ until we get $B$. Each step
has degree $p$. Thus
\[
 B\cong B^p[Z_1,\ldots,Z_h]/(Z_1^p-z_1^p,\ldots,Z_h^p-z_h^p).
\]
The derivation $\partial/\partial Z_1$ induces an $F$-derivation of
$B$ taking $z_1$ to $1$, so $dz_1\ne0$.

Write $f_i=h_i^p$ with $h_i\in B$. By normality both $h_i$ and
$h_i^{-1}$ are regular on $U_i$. Since $h_i^p=(g_{ij}h_j)^p$, we
have $h_i=g_{ij}h_j$. Thus the $s_i/h_i$ glue to a nowhere vanishing
section of $M$, a contradiction. Thus $p\nmid r$.

We now construct a regular complete intersection $Z$ of dimension
$n+1$ containing $Y$ after a purely transcendental extension of $K$.
For $2\le i\le k$ let $A_i$ be a form of degree $d_i-d_1$ whose
coefficients are independent variables. Denote by $S$ the affine
space of these coefficients over $K$. In $\PP^N_K\times S$ put
\[
 \mathcal Z=V(G_2,\ldots,G_k),\qquad G_i=F_i+A_iF_1.
\]
Outside $Y\times S$ we have $F_1\ne0$ on $\mathcal Z$. On the
chart $x_j\ne0$ we can solve $G_i=0$ for the coefficient of
$x_j^{d_i-d_1}$ in $A_i$ for each $i$. Thus $\mathcal Z$ is regular
of codimension $k-1$ there.

At a point of $Y\times S$, let $(A,\mathfrak m)$ be the local ring
of $\PP^N_K\times S$. Since $Y$ is regular, so is $Y\times S$.
Thus $A$ and $A/(F_1,\ldots,F_k)$ are regular of dimensions differing
by $k$. Hence the classes of $F_1,\ldots,F_k$
in $\mathfrak m/\mathfrak m^2$ are linearly independent. The same
holds for $F_1,G_2,\ldots,G_k$. Thus they form part of a regular
system of parameters. In particular, $\mathcal Z$ is regular of
codimension $k-1$ and $F_1$ cuts out $Y\times S$ on $\mathcal Z$
as an effective Cartier divisor.

Put $E=K(S)$. By localisation the generic fibres $Z$ and $Y_E$ of
$\mathcal Z$ and $Y\times S$ over $S$ are regular. By the first
paragraph we may replace $K$ by $E$ and $Y,L$ by their base changes.
Since $\dim Z=n+1\ge3$, by induction $\Pic(Z)=\mathbb Z[\OO_Z(1)]$.
It suffices to extend $L$ to $Z$.

We use the lifting argument suggested by Hartshorne for surfaces in
characteristic $0$. Put $d=d_1$ and $Y_j=V(F_1^{j+1})\subseteq Z$
for $j\ge0$. For $j\ge1$ the ideal of
$Y_{j-1}$ in $Y_j$ is isomorphic to $\OO_Y(-jd)$ and has square zero.
Thus we have an exact sequence
\[
 0\longrightarrow\OO_Y(-jd)\xrightarrow{\ u\mapsto 1+u\ }
 \OO_{Y_j}^*\longrightarrow\OO_{Y_{j-1}}^*\longrightarrow1.
\]
Since $H^1(Y,\OO_Y(-jd))=0$ by the Koszul resolution, we get
\[
 0\longrightarrow\Pic(Y_j)\longrightarrow\Pic(Y_{j-1})
 \xrightarrow{\ \delta_j\ }H^2(Y,\OO_Y(-jd)).
\]
If $n\ge3$, then $H^2(Y,\OO_Y(-jd))=0$ by the same resolution.
Suppose that $n=2$ and $L_{j-1}$ extends $L$ to $Y_{j-1}$.
Write $L^{\otimes r}\cong\OO_Y(a)$. Then
$L_{j-1}^{\otimes r}\cong\OO_{Y_{j-1}}(a)$ since
$\Pic(Y_{j-1})\to\Pic(Y)$ is injective. Hence
\[
 r\delta_j(L_{j-1})=\delta_j(\OO_{Y_{j-1}}(a))=0.
\]
Since $r$ is invertible in $K$, we get $\delta_j(L_{j-1})=0$.
Thus in either case we may take $L_0=L$ and line bundles $L_j$ on
$Y_j$ with isomorphisms $L_j|_{Y_{j-1}}\cong L_{j-1}$ for all $j\ge1$.

For $m\in\mathbb Z$ let $V_m\subseteq H^0(Y,L(m))$ be the subspace
of sections which lift compatibly to all the $Y_j$. By the exact
sequences
\[
 0\longrightarrow L(m-jd)\longrightarrow L_j(m)
 \longrightarrow L_{j-1}(m)\longrightarrow0,
\]
the cokernel of the restriction map on global sections has dimension
at most $h^1(Y,L(m-jd))$. For fixed $m$ this map is an isomorphism
for $j\gg0$ by Serre duality and Serre vanishing. Thus $V_m$ is the
image of $H^0(Y_j,L_j(m))$ in $H^0(Y,L(m))$ for $j\gg0$. Adding the
bounds for the dimensions of the successive cokernels, we get
\[
 \operatorname{codim} V_m
 \le\sum_{j\ge1}h^1(Y,L(m-jd))
 \le\sum_{b\in\mathbb Z}h^1(Y,L(b))<\infty,
\]
where for $b\ll0$ we use
$h^1(Y,L(b))=h^{n-1}(Y,\omega_Y\otimes L^{-1}(-b))=0$ since $n\ge2$.
Define $W_m\subseteq H^0(Y,L^{-1}(m))$ similarly using $L_j^{-1}$
and the induced isomorphisms $L_j^{-1}|_{Y_{j-1}}\cong L_{j-1}^{-1}$.

We claim that the base loci of $V_m$ and $W_m$ are finite for
$m\gg0$. Take an integer $e$ greater than both bounds for the
codimensions. Take $m$ so large that $L(m-e+1)$ and $L^{-1}(m-e+1)$
are globally generated. The codimensions of $V_m$ and $W_m$ are
unchanged after extension of scalars to an algebraic closure of $K$.
Over this field take distinct points $P_1,\ldots,P_e$ of $Y$. For each $i$ take a section of
$L(m-e+1)$ nonzero at $P_i$ and multiply it by $e-1$ linear forms,
one vanishing at each $P_j$ with $j\ne i$ and all nonzero at $P_i$.
Thus vanishing at $P_1,\ldots,P_e$ imposes $e$ independent conditions
on sections of $L(m)$. The same holds for $L^{-1}(m)$. Hence neither
base locus contains $e$ distinct geometric points.

Fix such an $m$. Take bases $s_1,\ldots,s_u$ of $V_m$ and
$t_1,\ldots,t_v$ of $W_m$ and choose compatible lifts to the $Y_j$.
If $(j+1)d>b$, then $H^i(Z,\OO_Z(b-(j+1)d))=0$ for $i=0,1$ by
the Koszul resolution. Thus restriction induces an isomorphism
\[
 H^0(Z,\OO_Z(b))\cong H^0(Y_j,\OO_{Y_j}(b)).
\]
Taking $b=2m$, we get a unique section $G_{i\ell}\in H^0(Z,\OO_Z(2m))$
whose restriction to each $Y_j$ is the product of the chosen lifts of
$s_i$ and $t_\ell$. Thus all the $2\times2$ minors of $(G_{i\ell})$
vanish on every $Y_j$. Taking $b=4m$, we see that they vanish on $Z$.

Put $U=Z\setminus V(G_{i\ell}\mid 1\le i\le u,\ 1\le\ell\le v)$.
By the Segre embedding the $G_{i\ell}$ define a morphism
$U\to\PP^{u-1}_K\times\PP^{v-1}_K$. Denote its composition with
the first projection by $\varphi$. Since $G_{i\ell}|_Y=s_it_\ell$,
$Y\setminus U$ is the union of the two base loci and $\varphi|_{U\cap Y}$ is given
by $s_1,\ldots,s_u$. In particular,
\[
 \varphi^*\OO_{\PP^{u-1}_K}(1)|_{U\cap Y}\cong L(m)|_{U\cap Y}.
\]
Take a divisor on $U$ representing $\varphi^*\OO_{\PP^{u-1}_K}(1)$
and denote by $D$ its closure in $Z$. Since $Z$ is regular, $D$ is
Cartier. Since $Y$ is normal of dimension at least $2$ and
$Y\setminus U$ is finite, the above isomorphism extends to
$\OO_Z(D)|_Y\cong L(m)$. Thus $L\cong\OO_Z(D)(-m)|_Y$. By the
description of $\Pic(Z)$ we have $L\cong\OO_Y(c)$ for some
$c\in\mathbb Z$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $R=\OO_{C,p}$ and $K=\Bbbk(C)$. Denote by
$\chi_K\colon X_K\to X'_K$ the isomorphism induced by $\chi^*$.
Since $X$ and $X'$ are smooth over $\Bbbk$, their generic fibres
$X_K$ and $X'_K$ are regular by localisation. As $n\ge3$, by
Lemma~\ref{lem:pic} we have
\[
 \Pic(X_K)=\mathbb Z[\OO_{X_K}(1)],\qquad
 \Pic(X'_K)=\mathbb Z[\OO_{X'_K}(1)].
\]
Since $\chi_K^*\OO_{X'_K}(1)$ is an ample generator of $\Pic(X_K)$,
$\chi_K^*\OO_{X'_K}(1)\cong\OO_{X_K}(1)$.

The restriction maps
\[
 \begin{aligned}
 \rho \colon H^0(\PP^N_K,\OO_{\PP^N_K}(1))&\longrightarrow
                  H^0(X_K,\OO_{X_K}(1)),\\
 \rho'\colon H^0(\PP^N_K,\OO_{\PP^N_K}(1))&\longrightarrow
                  H^0(X'_K,\OO_{X'_K}(1))
 \end{aligned}
\]
are isomorphisms by the Koszul resolution and $d_1\ge2$.
Fix an isomorphism $\chi_K^*\OO_{X'_K}(1)\cong\OO_{X_K}(1)$.
The automorphism
\[
 \rho^{-1}\circ\chi_K^*\circ\rho'\colon
 H^0(\PP^N_K,\OO_{\PP^N_K}(1))\longrightarrow
 H^0(\PP^N_K,\OO_{\PP^N_K}(1))
\]
induces $g\colon\PP^N_K\to\PP^N_K$ with $g|_{X_K}=\chi_K$.

Suppose that $(d_1,\ldots,d_k)\ne(2,2)$ or $N$ is even. As $X$ and
$X'$ are smooth, $X_R$ and $X'_R$ are regular. By
Theorem~\ref{thm:local}, $g\in\PGL_{N+1}(R)$. Take a matrix representing $g$ in
$\GL_{N+1}(\OO_{C,p})$. There is an open neighbourhood $V$ of $p$ in
$C$ on which the entries of the matrix and its inverse are regular.
Denote by $g_V\colon V\times\PP^N\to V\times\PP^N$ the induced
automorphism over $V$. Taking scheme-theoretic closures in
$V\times\PP^N$, by flatness we have
\[
 g_V(X|_V)=g_V(\overline{X_K})
     =\overline{g(X_K)}=\overline{X'_K}=X'|_V.
\]
Put $\chi_V=g_V|_{X|_V}\colon X|_V\to X'|_V$.
Since $X\to C$ is flat and $X'\to C$ is separated,
\[
 \chi_V|_{X_K}=\chi_K=\chi^*|_{X_K}
 \quad\Longrightarrow\quad
 \chi_V|_{V\cap C^*}=\chi^*|_{V\cap C^*}.
\]
Thus $\chi_V$ and $\chi^*$ glue to an isomorphism $\chi\colon X\to X'$
over $C$. By the same argument $\chi$ is uniquely determined by $\chi_K$.
For the last assertion see Example~\ref{ex:two}.
\end{proof}

\begin{corollary}\label{cor:surface}
In \cite[Conjecture~3.1]{Puk10} we may also take $M_*=k+2$ and,
up to permutation of the degrees,
\[
 S=\begin{cases}
     \{(2,2),(2,3)\}&\text{if }k=2,\\
     \{(2,2,2)\}&\text{if }k=3,\\
     \varnothing&\text{if }k\ge4.
   \end{cases}
\]
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:main} we may assume $n=2$. Put $K=\Bbbk(C)$
and $\Sigma=V(\operatorname{Fitt}_2(\Omega^1_{X/C}))$. Since Fitting
ideals commute with base change, $\Sigma$ cuts out the singular locus
on each geometric fibre by the Jacobian criterion. By Lemma~\ref{lem:sing}
over $\OO_{C,p}$, $\Sigma_p$ is finite. Since $\Sigma\to C$ is proper,
$\Sigma_{\overline K}$ is finite by upper semicontinuity of fibre
dimension. Thus $X_{\overline K}$ is regular in codimension one and,
being a complete intersection, is normal by Serre's criterion.

Put $q=\sum_{i=1}^k d_i-k-3$. By adjunction for the dualising sheaves,
\[
 \chi_K^*\OO_{X'_K}(q)\cong\chi_K^*\omega_{X'_K}
 \cong\omega_{X_K}\cong\OO_{X_K}(q).
\]
Suppose that $q\ne0$. Since $X_K$ is regular by localisation and
$\OO_{X_K}(1)$ has infinite order, $\Pic(X_K)$ is torsion-free by
Lemma~\ref{lem:pic}. Thus $\chi_K^*\OO_{X'_K}(1)\cong\OO_{X_K}(1)$.
Now apply Theorem~\ref{thm:local} as in the proof of
Theorem~\ref{thm:main}, noting that $N=4$ if $(d_1,\ldots,d_k)=(2,2)$.

If $q=0$, then $2k\le\sum_i d_i=k+3$. Hence
$(d_1,\ldots,d_k)=(2,3)$ or $(2,2,2)$. In both cases the same
argument applies if $\chi_K^*\OO_{X'_K}(1)\cong\OO_{X_K}(1)$.
\end{proof}

\begin{example}\label{ex:two}
Fix an integer $s\ge3$ and put $N=2s-1$. Take distinct
$\lambda_1,\ldots,\lambda_s\in\Bbbk$. Let $t$ be the coordinate of
$\A^1$ and write $[u:v]=[u_1:\cdots:u_s:v_1:\cdots:v_s]$ on $\PP^N$.
Let $X\subseteq\A^1\times\PP^N$ be defined by
\[
 Q_1=\sum_{i=1}^s u_iv_i=0,\qquad
 Q_2=\sum_{i=1}^s\lambda_i u_iv_i+\sum_{i=1}^s u_i^2
                         +t\sum_{i=1}^s v_i^2=0.
\]
Put $Q'_j(u,v,t)=Q_j(v,u,t)$ for $j=1,2$ and
$X'=V(Q'_1,Q'_2)$. On each fibre $Q_1$ is irreducible and
$Q_2$ is not a multiple of $Q_1$. Thus the fibres of $X$ and $X'$ are
complete intersections of two quadrics. Since the Hilbert polynomial
of the fibres is constant, $X$ and $X'$ are flat over $\A^1$.

Let $[u:v]\in\Sing X_0$. Since $V(Q_1)\subseteq\PP^N$ is smooth,
there exists $\mu\in\Bbbk$ such that
\[
 (\lambda_i-\mu)v_i+2u_i=(\lambda_i-\mu)u_i=0
             \qquad(1\le i\le s).
\]
If $\lambda_j\ne\mu$, then $u_j=v_j=0$. Hence $\mu=\lambda_i$ for
a unique $i$. Since $(Q_2-\mu Q_1)(u,v,0)=u_i^2=0$, we have $u_i=0$
also in characteristic $2$. Conversely, each $[0:e_i]$
is singular on $X_0$, where $e_1,\ldots,e_s$ are the coordinate vectors
of $\Bbbk^s$. Hence
\[
 \Sing X_0=\{[0:e_i]\mid 1\le i\le s\},\qquad
 \frac{\partial Q_2}{\partial t}(0,e_i,0)=1.
\]
Hence $X$ is smooth along $X_0$. Interchanging $u$ and $v$ gives an
isomorphism $\iota\colon X'\to X$ over $\A^1$. Since $X\to\A^1$ is
proper, $C=\A^1\setminus\operatorname{pr}_1(\Sing X)$ is an open
neighbourhood of $0$. Replacing $X$ and $X'$ by $X|_C$ and $X'|_C$,
we may assume that $X$ and $X'$ are smooth over $\Bbbk$.

Put $C^*=C\setminus\{0\}$. Since $Q'_j(u,tv,t)=tQ_j(u,v,t)$ for
$j=1,2$, we have an isomorphism over $C^*$
\[
 \chi^*\colon X|_{C^*}\longrightarrow X'|_{C^*},\qquad
 (t,[u:v])\longmapsto(t,[u:tv]).
\]
Its inverse is given by $(t,[u:v])\mapsto(t,[tu:v])$.
Put $U=X\cap\{u\ne0\}$. The morphism
\[
 f\colon U\longrightarrow X',\qquad (t,[u:v])\longmapsto(t,[u:tv])
\]
agrees with $\chi^*$ over $C^*$. If $\chi^*$ extends to a
$C$-isomorphism $\chi\colon X\to X'$, then $\chi|_U=f$ by separatedness
and the density of $U\cap X|_{C^*}$ in $U$.
By Lemma~\ref{lem:sing}, $U\cap X_0\ne\varnothing$. Thus
\[
 2s-3=\dim(U\cap X_0)=\dim\chi(U\cap X_0)
      \le\dim\{[u:0]\in\PP^{2s-1}\}=s-1,
\]
a contradiction. In particular, the involution
\[
 \iota|_{C^*}\circ\chi^*\colon X|_{C^*}\longrightarrow X|_{C^*},
 \qquad (t,[u:v])\longmapsto(t,[tv:u])
\]
does not extend to an automorphism of $X$ over $C$.
\end{example}

\end{document}